\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Embedding algebras in strongly clean rings},
  pdfauthor={Peter Graham}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\title{Embedding algebras in strongly clean rings}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
Every associative unital algebra over a field embeds as a unital algebra
in a strongly clean algebra over the same field. Bergman asked whether a prescribed element
can be made strongly clean in an extension, and observed that a positive answer would
give this embedding; we show that the answer is positive.
The key step is that the transpose of every linear endomorphism is strongly
clean on the full algebraic dual, and we give a direct proof. We claim no novelty
for this step; see the work on pure-injective modules, which Burgess and Raphael used to
embed every ring in a clean ring. As a consequence, there is
a strongly clean ring that is not directly finite and does not have stable
range one, which answers two questions of Nicholson negatively. The theorem and
both corollaries are checked in Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization
and text were produced by AI models from OpenAI and Anthropic, working under
the author's direction.
\end{abstract}
\medskip


\section{Introduction}

Rings are associative with identity, which homomorphisms preserve. An element is
\emph{clean} if it is the sum of an idempotent and a unit,
and \emph{strongly clean} if the two can be chosen to commute. A ring is clean, or
strongly clean, when all its elements are; see \cite{N}. Let $k$ be a field. Given a $k$-algebra $R$ and $x\in R$, Bergman
\cite[Question~2.2]{B} asks whether $x$ is strongly clean in some $k$-algebra
$R'\supseteq R$.

\begin{theorem}\label{thm:extension}
For each field $k$ and each unital $k$-algebra $R$ there is an injective
unital $k$-algebra homomorphism from $R$ into a strongly clean
$k$-algebra $S$.
\end{theorem}

Identify $R$ with its image. Then the answer to Bergman's question is yes, and one
extension $S$ serves every $x\in R$.
The closest earlier result we know of is due to Burgess and Raphael \cite[Theorem~2.1]{BR}, who
embed every ring in a clean ring, even as an essential extension, also starting from right
multiplication. They also treat strongly clean algebras over commutative zero-dimensional
rings \cite[Proposition~2.8(i) and the remark after it]{BR}.
Theorem~\ref{thm:extension} gives strongly clean in place of clean,
for algebras over a field and without essentiality.

Nicholson \cite[Questions~1 and~2]{N} asked whether every strongly clean ring
has stable range one (whenever $ap+bq=1$, some $a+bc$ is a unit) and is directly finite
($xy=1$ implies $yx=1$). Camillo, Dorsey and
Nielsen \cite[Theorem~21]{CDN} proved the latter for endomorphism rings of quasi-continuous modules.
Both answers are no, by Corollaries~\ref{cor:finite} and~\ref{cor:stable}.

The proof outline is due to Bergman \cite{B}, who gave two strongly clean
elements with $xy=1\ne yx$, observed that a positive answer to Question~2.2 would
give Theorem~\ref{thm:extension} by transfinite induction, and so a negative answer to
Nicholson's Question~2, and considered the dual space without a conclusion.

Let $V^*=\Hom_k(V,k)$ be the full algebraic dual of a $k$-vector
space $V$, and let $T^*f=fT$ for $T\in\End_k(V)$. In a product of maps the
rightmost acts first. We let $a\in R$ act on $R^*$ by the transpose of right multiplication by $a$,
which is strongly clean by Proposition~\ref{prop:dual} below. Iterating this countably often and
taking the direct limit proves Theorem~\ref{thm:extension}.

\begin{proposition}\label{prop:dual}
For every $k$-vector space $V$ and every $T\in\End_k(V)$, the transpose
$T^*$ is strongly clean in $\End_k(V^*)$.
\end{proposition}

We claim no novelty for Proposition~\ref{prop:dual}; see the results of
Huisgen-Zimmermann \cite{HZ} and of Camillo, Khurana, Lam, Nicholson and Zhou
\cite{CKLNZ} quoted at the end of Appendix~\ref{app:dual}.

\section{The embedding and its consequences}\label{sec:embedding}

Appendix~\ref{app:dual} proves Proposition~\ref{prop:dual} by splitting $V^*$ into three
$T^*$-invariant subspaces, with $T^*-1$ invertible on two of them and $T^*$ on the third.
The projection onto those two is the idempotent we need. The first comes from
Lemma~\ref{lem:lift}, which extends linear forms to $V$ from the subspace $U$ of vectors killed
by a power of $T$, linearly and compatibly with the transposes. The other two come from
splitting the annihilator of $U$.

\begin{proof}[Proof of Theorem~\ref{thm:extension}]
Apply Proposition~\ref{prop:dual} with $V=R$. For $a\in R$ let
$r_a(v)=va$. The map $R\to\End_k(R^*)$ sending $a$ to $r_a^*$ is linear, sends $1$ to the identity, and respects multiplication because
$r_b r_a=r_{ab}$ gives $r_a^*r_b^*=r_{ab}^*$. It is injective since
evaluating $r_a^*f$ at $1$ recovers $f(a)$ for every $f$, and linear
forms separate vectors. Every element of the image is strongly clean
in $\End_k(R^*)$.

Take $R_0=R$ and $R_{n+1}=\End_k(R_n^*)$ with these embeddings, and let $S$ be the
direct limit. All stage maps into $S$ are injective since the transition maps
are injective. Every element of $S$ comes from some $R_n$, and its image
in $R_{n+1}$ is strongly clean. Unital homomorphisms preserve this, so $S$ is strongly clean.
\end{proof}

\begin{corollary}[Negative answer to Nicholson's Question~2]\label{cor:finite}
Over every field $k$ there exists a strongly clean $k$-algebra $S$
which is not directly finite.
\end{corollary}

\begin{proof}
Take $R=\End_k(k^{\mathbb N})$ on the space of all sequences. Let $x$ drop the
first coordinate and let $y$ prepend a zero. Both maps are linear and $xy=1$,
whereas $yx$ sends the constant sequence of ones to a sequence with first entry
zero. The embedding of Theorem~\ref{thm:extension} preserves these
relations.
\end{proof}

\begin{corollary}[Negative answer to Nicholson's Question~1]\label{cor:stable}
The strongly clean algebra of Corollary~\ref{cor:finite} fails stable
range one.
\end{corollary}

Appendix~\ref{app:stable} gives the standard argument, for the right, left and unit forms of the
condition.

\section{Formal verification}\label{sec:lean}

Every numbered statement is checked in Lean~4 with Mathlib. In the
\href{https://github.com/6/clank-lab/tree/strongly-clean-embedding-v1/results/strongly-clean-embedding}{code} file \texttt{Challenge.lean}, \texttt{StronglyClean S} says each $a\in S$ is $e+w$ with $e^2=e$,
$w$ a unit and $ew=we$, and Theorem~\ref{thm:extension} is
\begin{quote}\ttfamily\small\frenchspacing
theorem extension (K : Type u) [Field K] (R : Type v) [Ring R] [Algebra K R] :\\
\hspace*{2em}$\exists$ (S : Type (max u v)) (\_ : Ring S) (\_ : Algebra K S)\\
\hspace*{3em}(f : R $\to_{\mathrm a}$[K] S), Function.Injective f $\wedge$ StronglyClean S
\end{quote}
Here \texttt{f} is a unital algebra homomorphism. Proposition~\ref{prop:dual} is
\texttt{transpose}, Lemma~\ref{lem:lift} is \texttt{lifting}, and
Corollaries~\ref{cor:finite} and~\ref{cor:stable} are \texttt{counterexample}, which
gives over each field one strongly clean algebra that is not directly finite and fails
all three forms of stable range one.
The remarks in Appendix~\ref{app:dual} are not in Lean,
and no proof uses them.

\begin{appendices}
\section{The transpose on the algebraic dual}\label{app:dual}

Let $V$ be any vector space over $k$ and let $T\in\End_k(V)$. Put
\[
 U=\bigcup_{n\geq 1}\ker T^n .
\]
This is a subspace since the kernels increase. It is invariant under $T$,
and $Tv\in U$ implies $v\in U$. Write $i\colon U\to V$ for inclusion,
$A$ for the restriction of $T$ to $U$, and $r\colon V^*\to U^*$ for
restriction of forms. Then $Ti=iA$ and $rT^*=A^*r$.

\begin{lemma}\label{lem:lift}
There is a linear map $s\colon U^*\to V^*$ with $rs=1$ and $T^*s=sA^*$.
\end{lemma}

\begin{proof}
Choose a linear retraction $p\colon V\to U$ of $i$ by extending a basis,
and put
\[
 q=1-ip,\qquad d=Ap-pT.
\]
Then $\ker q=iU$ and $di=0$. The map $f\mapsto fp$ is a section of $r$,
but the difference $(fp)T-(fA)p$ is $-fd$. We construct a correction
that vanishes on $iU$. It comes from a linear form $h$ on $\Hom_k(U,V)$ with
$h(q(TG-GA))=\tau(dG)$ for every $G$, where $\tau$ behaves like a trace.

We use a linear functional $\tau$ on $\End_k(U)$ with
\[
 \tau(u\mapsto f(u)x)=f(x)\qquad(f\in U^*,\ x\in U).
\]
Indeed, choose a basis $(u_j)_{j\in J}$ of $U$, take the diagonal of the operator's
matrix in this basis as a function on $J$, and apply any linear extension of summation
from finitely supported functions to all functions on $J$.
For the indicated operator the diagonal entries are $f(u_j)x_j$, where
$x_j$ are the coordinates of $x$. They have finite support
and sum to $f(x)$.

Define linear maps $D\colon H\to H$ and $L\colon H\to k$ on
$H=\Hom_k(U,V)$ by
\[
 D(G)=q(TG-GA),\qquad L(G)=\tau(dG).
\]
If $D(G)=0$, then $TG(u)-G(Au)\in iU$ for every $u$.
Whenever $G(Au)\in iU$ this forces $TG(u)\in iU$ and hence $G(u)\in iU$.
Descending from $A^nu=0$ for each $u$ shows that $G(U)\subseteq iU$.
Thus $dG=0$. Consequently $D(G)\mapsto L(G)$ is well defined and linear
on the image of $D$. Extend it linearly to $h\colon H\to k$.

For $f\in U^*$ and $v\in V$ let $G_{f,v}(u)=f(u)v$ and set
\[
 s(f)(v)=f(pv)+h(qG_{f,v}).
\]
The right side is linear in $f$ and in $v$, so $s$ is a linear map $U^*\to V^*$. On $v=iu$ the second
term vanishes and the first equals $f(u)$. Finally, writing $G=G_{f,v}$,
we have $G_{f,Tv}=TG$ and $G_{A^*f,v}=GA$, so
\begin{align*}
 s(f)(Tv)-s(A^*f)(v)
   &=-f(dv)+h\bigl(q(TG-GA)\bigr)\\
   &=-f(dv)+\tau(dG)=0.
\end{align*}
The last equality uses $dG(u)=f(u)dv$.
\end{proof}

\begin{remark}
We claim no novelty for the splitting in Lemma~\ref{lem:lift}; see Benson and Gnacadja
\cite[Remarks~2.3.3 and Theorem~2.3.5]{BG}, who show that the dual of a pure exact
sequence splits.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:dual}]
Keep the notation above and write $t$ for $T^*$,
viewing $V^*$ as a $k[t]$-module. Lemma~\ref{lem:lift} gives the invariant
direct sum
\[
 V^*=s(U^*)\oplus P,\qquad P=\ker r.
\]
On $U$ the operator $1-A$ is invertible with inverse
$u\mapsto\sum_{j\geq 0}A^ju$. The sum terminates on each vector,
and multiplying on either side telescopes to the identity. Transposing
this inverse and changing sign shows that $A^*-1$ is invertible.
Since $ts=sA^*$, it follows that $t-1$ is invertible on $s(U^*)$.

The operator $t$ maps $P$ onto itself. For $f\in P$, prescribe
\[
 g(Tv+u)=f(v)\qquad(v\in V,\ u\in U)
\]
on $TV+U$. This is well defined since $Tv\in U$ implies $v\in U$ and
hence $f(v)=0$. The prescription is linear. Any linear extension to $V$
lies in $P$ and satisfies $tg=f$.

To deal with the kernel, put
\[
 B=\{b\in P:t^nb=0\text{ for some }n\geq 1\}.
\]
This is a submodule. Every lift in $P$ under $t$ of an element killed
by $t^n$ is killed by $t^{n+1}$, so $tB=B$. Each polynomial $a$ prime
to $t$ acts bijectively on $B$. Indeed, on each kernel of $t^n$ in $P$
a B\'ezout identity for $a,t^n$ supplies a two-sided inverse preserving
the kernel. Writing a given nonzero polynomial as a power of $t$ times
such an $a$, we see that $B$ is divisible over $k[t]$.

Since $k[t]$ is a principal ideal domain, the divisible module $B$ is injective by Baer's
criterion, which the Lean proof also uses. Hence $P=B\oplus C$ for some submodule $C$. Since $tP=P$
and both summands are invariant, $tC=C$ by taking the $C$-component of
a lift. The kernel of $t$ on $C$ lies in $B\cap C=0$. Thus $t$ is
invertible on $C$. On $B$ the operator $t-1$ is invertible by the
polynomial argument above.

Let $E$ be the projection onto $s(U^*)\oplus B$ along $C$. All three spaces are
invariant, so $Et=tE$. On the image of $E$ the operator
$t-E$ is $t-1$ and on its kernel it is $t$. The direct sum of the two
inverses inverts $t-E$. Thus $t=E+(t-E)$ is a strongly clean
decomposition. This last step is the standard splitting criterion
\cite[Theorem~3, (3)$\Rightarrow$(1)]{N}.
\end{proof}

\begin{remark}
The introduction cites two results for Proposition~\ref{prop:dual}. The survey of Huisgen-Zimmermann
\cite[\S3]{HZ} shows, for rings $R$ and $S$, that if $N$ is an algebraically compact
(that is, pure-injective) left $R$-module and $M$ is an $R$-$S$-bimodule, then the left
$S$-module $\Hom_R(M,N)$ is algebraically compact. Burgess and Raphael
\cite[proof of Theorem~2.1]{BR} use the theorem that the endomorphism ring of a
pure-injective module is clean, and credit it to Camillo, Khurana, Lam, Nicholson and
Zhou \cite[Corollary~3.13]{CKLNZ}.
\end{remark}

\section{Stable range one}\label{app:stable}

A ring $S$ has right stable range one if, whenever $ap+bq=1$ in $S$, some $c\in S$
makes $a+bc$ right invertible. Nicholson's definition requires $a+bc$ to be a unit. The left
version asks that, whenever $pa+qb=1$ in $S$, some $c\in S$ makes $a+cb$ left
invertible. The elements $x$ and $y$ of Corollary~\ref{cor:finite} obstruct all
three forms.

\begin{proof}[Proof of Corollary~\ref{cor:stable}]
Let $xy=1\ne yx$. For the right form take $a=y$, $p=x$, $b=1-yx$ and $q=1$, so that
$ap+bq=1$. For every $c$ the element $z=y+(1-yx)c$ satisfies $xz=1$ since
$x(1-yx)=0$. If $zw=1$, then $x=x(zw)=(xz)w=w$, so $zx=1$. But then
$y=(zx)y=z(xy)=z$, forcing $yx=1$, a contradiction. In particular no such $z$ is
a unit. The left version follows from the same argument in the opposite ring, where
$x$ and $y$ exchange roles. There $a=x$, $p=y$, $b=1-yx$ and $q=1$.
\end{proof}

\end{appendices}

\end{document}